\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Fields controlling polynomial implications}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Fields Controlling Polynomial Implications over Finite Fields},
  pdfkeywords={polynomial implications, finite fields, Frobenian functions, zero patterns, monodromy}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\QB}{\overline{\mathbb Q}}
\newcommand{\Pa}{\mathcal P}
\newcommand{\frob}{\operatorname{Frob}}
\newcommand{\LC}{L_c}
\newcommand{\LP}{L_{\rm pat}}
\newcommand{\MF}{M^{\rm fin}}
\newcommand{\Sym}{\mathfrak S}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Tr}{Tr}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Fields Controlling Polynomial Implications\\[2pt] over Finite Fields}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
A finite list of polynomial equations determines which implications
between Boolean combinations of the equations hold over each finite
field. We measure the degree of the least Galois extension of $\Q$
whose Frobenius classes predict these answers in every sufficiently
large characteristic and at every extension degree.
For $s$ tests of degree at most $D$ in $n$ variables with a finite
geometric object set, the largest possible degree is
$((D^n)!)^{\binom{s}{n}}$. Even the truth value of one implication
can require this degree. Without restrictions on dimension or finiteness
the maximum is doubly exponential in $s$ for fixed $D\ge2$.
We prove the upper bound by taking a common rational slice and bounding
the field degree using compactly supported cohomology.
Every implication false over $\QB$ fails at primes of density at least
$D^{-\min(n,s)}$, and this bound is attained. The minimum
prime density $\Delta_D(s)$ for recovering the entire geometric
closure, with $n$ unrestricted, satisfies
$\log_2\log_2(1/\Delta_D(s))=s+O_D(\log s)$ for fixed $D\ge2$.
\end{abstract}


\section{Introduction}\label{sec:intro}

Each of $x^2=2$ and $y^2=3$ is solvable modulo half the primes, in
the sense of natural density. Both are solvable at a quarter of the
primes, since the quadratic fields are independent. When many questions
share equations and variables, how large a field predicts every answer?
How often do all the answers agree with those over $\QB$?

Fix positive integers $s,n,D$ and polynomials
$f_1,\ldots,f_s\in\Z[x_1,\ldots,x_n]$ of total degree at most $D$.
The \emph{atoms} are the tests $A_i=[f_i=0]$. One Boolean formula in
the atoms specifies the objects $X(k)\subseteq k^n$ over a field $k$.
Other formulas define predicates $P_e$ indexed by a finite set $E$.
We count the available atoms. Their reuse, the number of predicates,
the length of the formulas and the coefficient heights are unrestricted.
For $S\subseteq E$ and $e\in E$ write $S\Rightarrow e$ if every object
satisfying all premises in $S$ satisfies $P_e$. The \emph{implication
closure} is the operator
\[
 c_k(S)=\{e\in E:S\Rightarrow e\text{ holds over }k\}.
\]
In particular $c_k(S)=E$ when no object satisfies the premises.
We call $X(\QB)$ the geometric object set and $c_{\QB}$ the geometric closure.

A finite Galois extension $L/\Q$ in $\QB$ \emph{controls} the closure
if some class function $u$ on $\Gal(L/\Q)$ satisfies, outside a fixed
finite set of primes,
\begin{equation}\label{eq:control}
 c_{\F_{p^m}}=u(\frob_p^m)\qquad\text{for every }m\ge1.
\end{equation}
Here $\frob_p$ denotes
geometric Frobenius, defined up to conjugacy at unramified primes.
We use the same definition for an individual implication, with values
in $\{0,1\}$. Section~\ref{sec:control} proves that a least control field
exists under inclusion and that the identity gives the geometric answer.

Write $\LC$ for the least field for the closure, and put
\[
 \rho(c)=\operatorname{dens}\{p:c_{\F_p}=c_{\QB}\},
\]
where density is natural density within the primes. At fixed $s,D$,
let $M_D(s)$ and $\Delta_D(s)$ be the maximum of $[\LC:\Q]$ and the
minimum of $\rho(c)$ over all systems in any number of variables.
Let $\MF_D(s,n)$ denote the maximum degree with $n$ fixed and
$X(\QB)$ finite. The bounds proved below ensure these extrema exist.

\begin{theorem}[Extremal degrees]\label{thm:main}
For all $s,n,D\ge1$,
\begin{equation}\label{eq:exact}
 \MF_D(s,n)=\big((D^n)!\big)^{\binom{s}{n}}.
\end{equation}
The same maximum holds for the degree of the least field of a single implication
in this finite setting. For fixed $D\ge2$, as $s\to\infty$,
\[
 \log \max_n\MF_D(s,n)=\Theta_D\big(\sqrt{s}\,(D+1)^s\big),
 \qquad M_D(s)=2^{\,2^{\Theta_D(s)}}.
\]
In degree one $M_1(s)=1$.
\end{theorem}

\begin{theorem}[Detection by primes]\label{thm:dens}
For fixed $n,s,D$, the smallest density of primes witnessing the
failure of an implication false over $\QB$ is $D^{-\min(n,s)}$.
For simultaneous recovery with $n$ unrestricted, $D\ge2$ and
$h=\lceil s/2\rceil$,
\begin{equation}\label{eq:both}
 D^{-s2^{s-1}}\ \le\ \Delta_D(s)\ \le\ 2^{-h\binom{s}{h}}.
\end{equation}
In particular, $\log_2\log_2(1/\Delta_D(s))=s+O_D(\log s)$ for fixed
$D\ge2$. We have $\Delta_1(s)=1$.
\end{theorem}

For a concrete comparison take three quadratic tests in two variables
and keep precisely the objects satisfying two tests. Use the same
labels in both examples, one for each test and a label that is always
false. The following values will be computed explicitly.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
System & Least field degree & Recovery density\\
\midrule
Three quartic eliminants (Section~\ref{sec:example}) & $13\,824$ & $125/512$\\
Six independent square classes (Section~\ref{sec:squares}) & $64$ & $1/64$\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Relation to existing results and outline}

Ax~\cite[\S9 and Theorem~12]{Ax} reduces elementary sentences over
finite fields to one-variable statements up to finitely many exceptions.
For prime fields J\"arviniemi~\cite[Theorem~1.2]{Jar} expresses the set
of primes of solvability of a system by a single polynomial. These
qualitative reductions allow the degree of the replacement to change.
The least field of a Frobenian function is treated in
Serre~\cite[\S3.3]{Serre}. The implication formulation and the cost
of realization by finite Galois sets are studied in~\cite{LiImp}.
Here we bound the degree of the least field in terms of the
\emph{original} equations.

Section~\ref{sec:finite} refines the component count of Jeronimo and
Sabia~\cite[proof of Theorem~2]{JS} by recording which equations lower
the dimension. To attain the resulting bound we use symmetric
monodromy. For one general system see Esterov~\cite{Esterov}.
The product for overlapping subsystems is also accessible through
Entin's theorem on reducible curves~\cite{Entin}. We give an explicit
degeneration and show why the resulting field survives passage from
point sets to implication answers.

Section~\ref{sec:density} compares individual and simultaneous
detection. In the separate univariate case the reciprocal product
bound already occurs in~\cite[Remarks~2.7--2.8]{Jar}. We allow shared
variables, inequations and arbitrary Boolean formulas, keeping track
of dimension. The small-coefficient construction in
Section~\ref{sec:sparse} uses root orders related to the fixed-base
extension problem in~\cite{LiLocal}.

Sections~\ref{sec:slice}--\ref{sec:bounds} treat unrestricted dimension.
A parallel-section congruence~\cite{HB} and Bertini give a common
rational slice. We use algebraic Chebotarev methods~\cite{Rajan,Serre}
and bounds of Wan and Zhang~\cite{WZ} to obtain divisibility for the
degree of the least field controlling the entire vector of zero patterns.

\section{From zero patterns to least fields}\label{sec:control}

Write $[s]=\{1,\ldots,s\}$. The exact cell of $I\subseteq[s]$ and the
set of realized patterns are
\[
 V_I=\{x:\{i:f_i(x)=0\}=I\},
 \qquad \Pa_k=\{I:V_I(k)\ne\varnothing\}.
\]
Let $\mathcal C\subseteq 2^{[s]}$ be the family of patterns selected
by the object formula. For each $I\in\mathcal C$ let $T(I)\subseteq E$
be its set of true predicates, evaluated as Boolean formulas at $I$.
Then
\begin{equation}\label{eq:intersect}
 c_k(S)=\bigcap_{\substack{I\in\mathcal C\cap\Pa_k\\ S\subseteq T(I)}}T(I),
 \qquad\bigcap\varnothing=E.
\end{equation}
Thus $\Pa_k$ determines the closure, even if some different families
of realized patterns yield identical closures.
Conversely take all points as objects and include the labels $A_i,\neg A_i$
and a false label $\bot$, expressible as $A_1\land\neg A_1$.
The premises specifying $I$ imply $\bot$ exactly when $I\notin\Pa_k$.
Thus the extreme degrees and densities without any restriction on $X$
can equally be computed for the whole pattern function.

\begin{lemma}[Simultaneous control]\label{lem:spread}
Each $V_I$ admits a finite disjoint partition over $\QB$ into
geometrically integral locally closed pieces permuted by Galois.
One may take all pieces over one finite Galois extension $K/\Q$.
Outside a finite set of primes, for $q=p^m$ and $g=\frob_p^m$ in
$\Gal(K/\Q)$, the following hold for every $m\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every $\F_q$-point belongs to a piece fixed setwise by $g$.
\item Each fixed piece of dimension $d>0$ contributes
$q^d+O(q^{d-1/2})$ points, and each fixed zero-dimensional piece contributes one.
The constants are independent of $p,m$.
\end{enumerate}
In particular $I\in\Pa_{\F_q}$ exactly when $g$ fixes some piece of $V_I$.
\end{lemma}
\begin{proof}
Work with reduced varieties. On each geometric irreducible component
take its smooth locus away from every other component. The remaining
closed subset has smaller dimension. Iteration gives the asserted
partition, since the operation commutes with Galois. Choose $K$ to
contain the coefficients of equations for all pieces and their boundaries.

Spread this finite diagram over the integers of $K$ with finitely many
primes inverted. Smoothness, geometric irreducibility and dimension
persist after shrinking the base~\cite{Stacks}. The finitely many
incidences, exclusions and covering assertions also persist, by
constructibility of the images of their failure loci. Enlarge the
exceptional set to include ramified primes. A prime above $p$ identifies
the permutation of the reduced pieces by Frobenius with the action on the
original labels. Disjointness gives (i). A fixed piece descends to
$\F_q$ by Galois descent. Its projective closure and boundary have
uniformly bounded degrees, as there are finitely many presentations of
bounded degree before reduction. Lang--Weil~\cite{LW} on the closure,
with the boundary contributing $O(q^{d-1})$ for $d>0$, gives (ii).
A geometrically integral zero-dimensional piece is a single geometric
point. Increasing the lower threshold for $p$ guarantees positivity
in (ii) for every $m$ at once.
\end{proof}

\begin{lemma}[Least quotient]\label{lem:least}
Let $u$ describe the closure, an individual implication or the patterns
on $G=\Gal(K/\Q)$. The least field for the description is $K^{N_u}$,
where
\[
 N_u=\{a\in G:u(ga)=u(g)\text{ for every }g\in G\}.
\]
The density of the geometric answer is $|u^{-1}(u(1))|/|G|$.
In particular, a singleton fibre over $u(1)$ forces $N_u=1$.
\end{lemma}
\begin{proof}
Right periods form a subgroup, normal by conjugation invariance.
The function factors through $G/N_u$. For another control field, pull
both functions back to the compositum. By Chebotarev, agreement for
almost all primes with $m=1$ forces equality on every conjugacy class.
The kernel of restriction to the other field therefore maps into $N_u$,
which proves minimality. At the identity every geometric piece in
Lemma~\ref{lem:spread} is fixed, so the function there gives the
geometric answer. Chebotarev gives the stated density. Finally every
period belongs to the identity fibre, by taking $g=1$.
\end{proof}

In particular $\LC\subseteq\LP$, where $\LP$ is the least pattern
field, and $\rho(c)\ge[\LC:\Q]^{-1}$. The inequality can be strict.

\begin{remark}[Reading one pattern at a time]\label{rem:labels}
Suppose the selected patterns all have size $h$. Use the labels
$A_1,\ldots,A_s,\bot$. For $I\in\mathcal C$, no other selected
pattern contains $I$. Consequently
\[
 \{A_i:i\in I\}\Rightarrow\bot\text{ holds over }k
 \quad\Longleftrightarrow\quad I\notin\Pa_k .
\]
The closure therefore recovers $\mathcal C\cap\Pa_k$. The extra
label $\bot$ ensures this also works for $h=s$.
\end{remark}

\section{The exact degree for finite object sets}\label{sec:finite}

The upper and lower bounds agree even if the tests have different
degree budgets. Let the positive integers $d_i$ bound $\deg f_i$ and write
$N_J=\prod_{i\in J}d_i$.

\begin{theorem}\label{thm:mixed}
Among systems with $X(\QB)$ finite and degrees bounded by
$d_1,\ldots,d_s$ in $n$ variables, the maximum of $[\LC:\Q]$ is
\begin{equation}\label{eq:mixed}
 \prod_{\substack{J\subseteq[s]\\|J|=n}} N_J!\, .
\end{equation}
In fact every such degree divides this product.
\end{theorem}

\subsection{Keeping track of the cuts}

Start with $\A^n_{\QB}$ and process the polynomials in order. Keep
irreducible locally closed sets, open in their closures. For a current
set $Y$ contained in $f_i=0$, keep $Y$ with the test marked true.
Otherwise keep the nonempty open part where $f_i\ne0$, and also the
irreducible components of $Y\cap\{f_i=0\}$, if any. The latter children
have dimension $\dim Y-1$ by the principal ideal theorem. Call this a
\emph{drop} at $i$. Their degrees sum to at most $d_i\deg Y$ by the
affine B\'ezout inequality~\cite{Heintz}. Here degrees are taken on
projective closures. Intersecting children may occur. We retain a
separate history for each path.

For any prescribed set of drop positions there is at most one continuation
without a drop at each remaining step from a given node. Induction shows
that the sum of the degrees of the leaves with drop positions $J$ is
at most $N_J$. Every point leaf has $|J|=n$. The set $\Omega_J$ of
distinct such points is Galois invariant, since Galois preserves the
entire construction and the indices of drops. Consequently
\[
 |\Omega_J|\le N_J.
\]
Every point of $X(\QB)$ lies on a leaf. The object formula is constant
there, so a positive-dimensional leaf through the point would contradict
finiteness. Thus the field generated by the coordinates of all
$\Omega_J$ controls the objects and their predicates. Indeed, the
selected cells are finite sets of points and these descriptions persist
after good reduction as in Lemma~\ref{lem:spread}. Its Galois group
embeds in $\prod_J\Sym(\Omega_J)$. Lemma~\ref{lem:least} gives the
divisibility in Theorem~\ref{thm:mixed}. This also proves the assertion
for $n>s$. The object set must then be geometrically empty, and the
constant false object formula attains the empty product $1$.

\subsection{Simultaneous symmetric groups}\label{sec:mon}

The individual splitting fields could in principle intersect. To
control their joint Galois action we use the criterion of
Entin~\cite[Proposition~3.1]{Entin} in its characteristic-zero form.
We include the group argument and verify its hypotheses directly.

\begin{lemma}\label{lem:prod}
If $1\le n\le s$, there are integral polynomials within the given
budgets such that each subsystem indexed by an $n$-set $J$ cuts out
$N_J$ distinct affine geometric points, no $n+1$ equations have a
common zero, and the Galois action on the list of point sets has image
\[
 \prod_{|J|=n}\Sym_{N_J}.
\]
\end{lemma}
\begin{proof}
Let $T$ be the affine space over $\Q$ of all coefficients through the
prescribed degrees. Work first over $\mathbb C$. For each $J$ impose
the open conditions that the homogenized equations of degrees $d_i$,
$i\in J$, have no solution at infinity and meet transversely at every
affine solution. These are open by properness, and each is achievable
by separate univariate equations in the $n$ coordinates. On the
intersection $U$ of these finitely many nonempty opens we get finite
\'etale covers of degrees $N_J$ by projective B\'ezout and the Jacobian
criterion. Choose one base point of the connected open $U$. Continuation around
loops permutes the points in each fibre, giving a subgroup of the
displayed product.

\emph{Each projection is doubly transitive when $N_J>1$.}
Consider an ordered pair of distinct points of $\A^n$. Evaluation at
the two points gives two independent linear conditions on each of the
coefficient blocks in $J$, because constants and linear forms separate
the points. Thus the incidence space of systems vanishing there, as the
pair varies, is a vector bundle over the irreducible space of such pairs.
Its restriction over $U$ is nonempty and irreducible. Connectedness of
this ordered-pair cover proves the assertion.

\emph{A loop can exchange two points in just one projection.}
Fix $J$ with $N=N_J>1$. Order its equations so that the last degree is
at least two, writing the ordered degrees as $e_1,\ldots,e_n$.
Specialize these equations to
\begin{equation}\label{eq:branch}
 x_j^{e_j}-x_{j+1}=0\quad(1\le j<n),\qquad
 x_n^{e_n}-Nx_1+N-1=0.
\end{equation}
There are no points at infinity. The last leading form forces $x_n=0$
there, and descending induction forces every coordinate to vanish,
including across linear equations. Elimination leaves
$P(t)=t^N-Nt+N-1$. At a critical point $\alpha^{N-1}=1$ one has
$P(\alpha)=(N-1)(1-\alpha)$. Hence there is one double root at $1$
and all other roots are simple.

We check that the remaining coefficient blocks can be chosen so that
\emph{every other} $n$-subset is good at this specialization. Fix one
such subset $J'$. Assign its new equations bijectively to the omitted
positions of~\eqref{eq:branch}, replacing a missing equation at $j$ by
$x_j^{d_i}=a_j$ of the incoming degree. The retained dependencies
$x_j^{e_j}=x_{j+1}$ or $x_n^{e_n}=Nx_1-(N-1)$ form chains, since a
proper subfamily breaks the cycle. Start at a replacement and solve
backwards along each chain. Generic nonzero $a_j$ avoid all zero
right-hand sides. Indeed a zero at any vertex, propagated forward
along the retained equations, would prescribe one exceptional terminal
value. There are only finitely many vertices to consider. Thus all roots are simple and the triangular Jacobian is
invertible. At infinity the replacements force their own coordinates
to vanish and the same backward induction works. Good choices for
$J'$ therefore form a nonempty open in the space of remaining blocks.
The intersection of these opens is nonempty by irreducibility.

Fix such a choice. Vary the constant in the last equation of
\eqref{eq:branch} by a small complex parameter. The punctured small
disc lies in $U$. A loop around its center exchanges the two roots
near $1$, by the simple quadratic ramification, and fixes the other
roots. Each other cover extends \'etale across the center, so its
permutation is trivial. Transport to a common base point preserves
this support property. Conjugating by the doubly transitive projection
gives every transposition in the chosen factor alone. Doing this for
each $J$ proves the asserted product for geometric monodromy.

\emph{Specialization.}
The cover of $U$ ordering the points in each fibre is a torsor under
the displayed product, defined over $\Q$. Full complex monodromy
makes this cover geometrically connected. We may further exclude every
$n+1$-fold intersection. This removes only a proper closed subset in
$U$, since an additional equation can avoid a given finite fibre.
Over $\mathbb C$ the ordering cover is smooth, being \'etale over
a smooth open. As it is connected, it is irreducible. Its restriction
to the smaller open is therefore still geometrically connected. Hilbert irreducibility~\cite[Proposition~3.3.1 and
Theorem~3.4.1]{Topics} gives a rational specialization with connected
ordering fibre. The Galois image acts transitively on the orderings
and hence equals the whole product, which acts regularly on them.
Clearing denominators completes the construction.
\end{proof}

\Needspace{18\baselineskip}
\begin{remark}[The geometric product via hyperplane sections]\label{rem:entin}
One can also deduce the product before specialization from
Entin~\cite[Theorem~2]{Entin}. Fix $i$ with $d_i>1$ and fix the
other equations generally in projective space. Each $(n-1)$-subset of
them cuts out an integral curve by successive Bertini, with $\mathbb P^1$
itself for $n=1$. These curves are distinct, since any $n$ equations
among the fixed ones meet in dimension zero. After the $d_i$-uple
Veronese embedding their degrees are $N_J$, for $J$ containing $i$.
These degrees are at least two. Varying equation $i$ gives the
hyperplane sections of their union. One may work in its linear span,
since hyperplanes restricting to a given hyperplane of the span form
an affine space. In characteristic zero the curve is reflexive and Entin's theorem gives
the full product on these components. Restricting to a nonempty open
of good sections preserves the connected ordering cover. Passing from
projective coefficients to coefficient vectors does so as well, since
the latter form a locally trivial $\mathbb G_m$-bundle. All factors
outside this list stay fixed. Each such subproduct is normal, so it
is unchanged under transport to a common base point. Varying $i$ covers every
nontrivial factor. The degeneration in~\eqref{eq:branch} instead
exhibits each isolated transposition explicitly.
\end{remark}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:mixed}]
Suppose $n\le s$. Select exactly the patterns with $n$ true tests in
Lemma~\ref{lem:prod} and use Remark~\ref{rem:labels}. The absence of
$(n+1)$-fold intersections makes the fibre for $J$ exactly the cell
$V_J$. Thus the closure records the fixed-point indicator of every
coordinate permutation separately.

For $b\ge2$ the fixed-point indicator on $\Sym_b$ has trivial subgroup
of right periods. Indeed the subgroup is normal and every one of its
elements has a fixed point, by evaluation at the identity. A nontrivial
normal subgroup would be transitive, since its orbits are blocks in
a primitive faithful action. A transitive group has average fixed-point
count one, whereas the identity fixes $b$ points. Some element would
have no fixed point, a contradiction. The factor $\Sym_1$ is trivial.
Each coordinate of a period of the whole table is therefore the
identity. Lemma~\ref{lem:least} retains the full product.
\end{proof}

\begin{corollary}[One implication can require the full degree]\label{cor:one}
Under the same finite-object hypothesis the maximum degree for predicting
a single implication is also~\eqref{eq:mixed}.
\end{corollary}
\begin{proof}
The upper bound follows by forgetting all other answers. For equality
use the same polynomials and retain only the patterns $J$ of size $n$
with $N_J>1$. Use just the implication $\varnothing\Rightarrow\bot$,
which holds precisely when there is no object. In the product group
its truth set is
\[
 \prod_{J:\,|J|=n,\,N_J>1}\mathcal D_{N_J},
 \qquad \mathcal D_b=\{\pi\in\Sym_b:\pi\text{ has no fixed point}\},
\]
omitting trivial factors. Every displayed set is nonempty. A right
translation preserving the product must preserve each projection.
Each projection has trivial period subgroup by the preceding proof,
since complementation preserves periods. If there are no factors,
use the empty object set. This proves the claim also when $n>s$.
\end{proof}

Putting $d_i=D$ proves~\eqref{eq:exact}. For fixed $D\ge2$ the logarithm
of the right side is comparable to $n\binom{s}{n}D^n$ for $1\le n\le s$,
by Stirling's formula. Dividing $\binom{s}{n}D^n$ by $(1+D)^s$ gives
the mass function of a binomial distribution with parameter $D/(1+D)$.
Its maximum is of order $s^{-1/2}$ at $n=Ds/(1+D)+O(1)$, again by
Stirling. Using $n\le s$ for the upper bound gives the finite-locus
asymptotic in Theorem~\ref{thm:main}.

\subsection{A certificate using three quadratics}\label{sec:example}

Take $s=3,n=D=2$, select exactly two true tests and use the labels
$A_1,A_2,A_3,\bot$. Put
\[
 f_1=x^2-y,\qquad f_2=y^2-x-1,\qquad
 f_3=x^2+y^2+x+3y+1.
\]
For pairs $12,13$ substitute $y=x^2$ and for $23$ substitute $x=y^2-1$.
The respective polynomials in the remaining coordinate are
\[
 P_{12}=T^4-T-1,\qquad P_{13}=T^4+4T^2+T+1,\qquad
 P_{23}=T^4+3T+1.
\]
The resultant of the first two is $176$, excluding any triple solution
over $\QB$. The following entries list the degrees of the distinct
irreducible factors modulo $p$. They can be checked by counting roots
and testing irreducible quadratics. Each of the twelve polynomial reductions is squarefree.
\begin{center}
\begin{tabular}{rccc}
\toprule
$p$ & $P_{12}$ & $P_{13}$ & $P_{23}$\\
\midrule
2  & $4$ & $4$ & $4$\\
37 & $2,1,1$ & $3,1$ & $3,1$\\
23 & $3,1$ & $2,1,1$ & $3,1$\\
13 & $3,1$ & $3,1$ & $2,1,1$\\
\bottomrule
\end{tabular}
\end{center}
Each projection contains a $4$-cycle and a $3$-cycle. Its order is
divisible by $12$, and it cannot be the index-two subgroup $A_4$.
Cubing Frobenius in each of the last three rows produces a transposition
in just one factor. Conjugation proves the full product. At $2$ the
three reductions coincide. Each is squarefree, so $2$ is unramified
in each splitting field and hence in their compositum. This gives
the three cycle types even though the full partition need not have
good reduction at $2$.

Of the $24$ permutations of four letters, $15$ have a fixed point.
Thus $[\LC:\Q]=24^3=13\,824$ and $\rho(c)=(15/24)^3=125/512$.
For the single implication in Corollary~\ref{cor:one}, the field
degree is still $13\,824$. Its geometric answer is false, and one
fixed point in any factor suffices to witness failure. The density
of that answer is $1-(9/24)^3=485/512$.

More generally, the construction of Theorem~\ref{thm:mixed} that
records every $n$-subset has recovery density
$\prod_{|J|=n}\big(\sum_{j=1}^{N_J}(-1)^{j+1}/j!\big)$ by inclusion--exclusion.

\section{Prime densities for one witness and for all patterns}\label{sec:density}

\subsection{How many equations can affect the witness bound?}

Keep the degree bounds $d_i\ge1$ of Section~\ref{sec:finite}. Define
\[
 m_n(I)=\max_{\substack{J\subseteq I\\|J|\le n}}\prod_{i\in J}d_i.
\]
This is the product of the largest $\min(n,|I|)$ budgets in $I$,
with the empty product equal to one. In this section the geometric
object set may have any dimension.

\begin{proposition}[A bound for any list of patterns]\label{prop:witness}
Let $\mathcal A\subseteq\Pa_{\QB}$. Then
\begin{equation}\label{eq:family}
 \operatorname{dens}\{p:\mathcal A\subseteq\Pa_{\F_p}\}
 \ \ge\ \prod_{I\in\mathcal A}m_n(I)^{-1}.
\end{equation}
\end{proposition}
\begin{proof}
For each $I\in\mathcal A$, choose a point of $V_I(\QB)$ and process
only the equations in $I$, in a fixed order, starting at $\A^n$.
If an equation vanishes identically on the current irreducible variety,
keep that variety. Otherwise pass to an irreducible component of the
intersection containing the chosen point. This step lowers dimension by
one. The sum of degrees of all possible children is at most $d_i$
times the degree of their parent by B\'ezout.

The terminal variety $Y_I$ contains the point and satisfies all
equations in $I$. Every Galois conjugate follows a path with the same
set $J$ of dimension drops. The degree count of
Section~\ref{sec:finite} bounds the orbit size by
$\prod_{i\in J}d_i\le m_n(I)$, since $|J|\le n$. The inequalities
remove only a proper closed subset of $Y_I$, as the chosen point
survives. Thus $Y_I\cap V_I$ is nonempty and geometrically integral.

Over a common finite Galois extension take the intersection of the
setwise stabilizers of all $Y_I$. Its index is at most
$\prod_{I\in\mathcal A}m_n(I)$. An element of this intersection fixes
each open piece $Y_I\cap V_I$ setwise. At good primes such a Frobenius
supplies a point in each cell by descent and Lang--Weil, as in
Lemma~\ref{lem:spread}. The same holds on the union of the conjugates
of the subgroup. Chebotarev gives~\eqref{eq:family}. Existence of the
density itself follows from Lemma~\ref{lem:spread}.
\end{proof}

\begin{corollary}[Sharp individual density]\label{cor:witness}
For fixed $n$ and budgets $d_1,\ldots,d_s$, the smallest density of
primes witnessing failure of a geometrically false implication is
$m_n([s])^{-1}$.
\end{corollary}
\begin{proof}
A geometric counterexample gives a whole witness cell $V_I$, so
Proposition~\ref{prop:witness} gives the lower bound. For equality,
choose $J$ indexing the largest $\min(n,s)$ budgets. Take distinct
primes $p_i\equiv1\bmod d_i$ for $i\in J$ and the cyclic degree-$d_i$
subfields $K_i$ of $\Q(\zeta_{p_i})$. The fields are jointly linearly
disjoint by the Chinese remainder theorem. In a separate variable for
each $i\in J$, use as $f_i$ the minimal polynomial of an integral
generator of $K_i$. Any remaining tests may be constant, and extra
variables are free. With all tuples allowed, take the implication
$\{A_i:i\in J\}\Rightarrow\bot$.
Outside finitely many primes its failure is equivalent to complete
splitting in the compositum, by the regular action on each root set.
The density is $\prod_{i\in J}d_i^{-1}$. The reciprocal product for
separate univariate equations is the case discussed
in~\cite[Remarks~2.7--2.8]{Jar}.
\end{proof}

For the full closure, specialize to $d_i=D$ for every $i$. Take $\mathcal A=\mathcal C\cap\Pa_{\QB}$ in
\eqref{eq:family}. No geometrically empty cell appears at good primes,
so~\eqref{eq:intersect} gives
\[
 \rho(c)\ge\prod_{I\in\mathcal C\cap\Pa_{\QB}}m_n(I)^{-1}
 \ge D^{-\sum_{I\subseteq[s]}\min(n,|I|)}
 \ge D^{-s2^{s-1}}.
\]
This proves the left side of~\eqref{eq:both}.

\subsection{Independent square classes from overlapping systems}\label{sec:squares}

\begin{proposition}[Sharp simultaneous density at a fixed size]\label{prop:square}
Let $1\le h\le s$ and let $\mathcal C$ be any family of $h$-subsets of
$[s]$. For systems in $h$ variables of degree at most two whose object
formula selects exactly $\mathcal C$,
the smallest recovery density is $2^{-h|\mathcal C|}$. One list of
$s$ quadratics works for all choices of $\mathcal C$, with finite
geometric object sets and $[\LC:\Q]=2^{h|\mathcal C|}$ for the labels
of Remark~\ref{rem:labels}.
\end{proposition}
\begin{proof}
Apply~\eqref{eq:family} with $d_i=2$ and
$\mathcal A=\mathcal C\cap\Pa_{\QB}$. The resulting bound
$2^{-h|\mathcal A|}$ is at least $2^{-h|\mathcal C|}$.
For equality use the $s$-by-$h$ Cauchy matrix $A=(1/(i+j-1))_{i,j}$, all of whose
square minors are nonzero by the Cauchy determinant formula.
With $b\in\Z^s$ to be chosen, use the tests
\begin{equation}\label{eq:crt}
 \sum_{j=1}^h A_{ij} x_j^2=b_i\qquad(1\le i\le s),
\end{equation}
clearing denominators. For $|I|=h$ let $A_I,b_I$ denote the rows
in $I$ and write
\[
 L_{I,j}(b)=(A_I^{-1}b_I)_j,\qquad 1\le j\le h.
\]
These are pairwise nonproportional linear forms. The support of each
is exactly $I$ by the cofactor formula, and the rows of a single
inverse are linearly independent.

Set $a=h\binom{s}{h}$. For each form $L$ choose a distinct odd prime
$r_L>a$ at which all forms are integral, nonzero, and pairwise
nonproportional modulo $r_L$. Only finitely many primes are forbidden.
On the hyperplane $L=0$ modulo $r_L$, choose a vector at which all
other forms are nonzero. For $s\ge2$ this is possible because the
other intersections cover at most $(a-1)r_L^{s-2}$ vectors. For $s=1$
there is no other form. Lift the vector modulo $r_L^2$ so that
$L(b)\equiv r_L\bmod r_L^2$, using a unit coefficient of $L$.
Combine the prescriptions coordinatewise by the Chinese remainder
theorem. At the resulting $b$ the matrix of valuations is the identity,
\[
 v_{r_L}(L'(b))=\begin{cases}1&L=L',\\0&L\ne L'.\end{cases}
\]
Thus all $a$ values are nonzero with independent square classes in
$\Q^\times/\Q^{\times2}$. They are also distinct. A solution to $h+1$
equations would give identical squared coordinates from different
$h$-subsets, which is impossible.

Select the cells in $\mathcal C$. Each has $2^h$ geometric points.
Adjoin just the square roots of $L_{I,j}(b)$ for $I\in\mathcal C$
and $1\le j\le h$. By independence of square classes the Galois group
consists of all $2^{h|\mathcal C|}$ sign choices. A pattern $I$ is
present at a good prime exactly when its $h$ signs are all positive.
By Remark~\ref{rem:labels}, recovery of the closure is equivalent to
presence of every selected pattern. The identity alone gives this
answer. Lemma~\ref{lem:least} gives both the field degree and the
density, including the trivial case $\mathcal C=\varnothing$.
\end{proof}

For an explicit comparison with Section~\ref{sec:example}, take $s=3$,
$h=2$, all three pairs and $b=(1,1,4)^{\mathsf T}$ in~\eqref{eq:crt}. The squared
coordinates for $12,13,23$, respectively, are
\[
 (-2,6),\qquad (-21,44),\qquad (-78,120).
\]
In any square-class relation, the valuations at $7,11,13,5$ eliminate
the last four entries individually. The valuation at $3$ and then at
$2$ eliminate the first two. Thus this system has least degree $64$
and density $1/64$ with the same budgets and labels as the degree
$13\,824$ example.

Taking all $h$-subsets with $h=\lceil s/2\rceil$ proves the upper bound in~\eqref{eq:both}.
More explicitly, for fixed $D\ge2$,
\[
 s+\tfrac12\log_2 s-O(1)
 \ \le\ \log_2\log_2(1/\Delta_D(s))
 \ \le\ s+\log_2 s+O_D(1).
\]
These estimates leave a factor of order $\sqrt{s}$ between the bounds
on $\log(1/\Delta_D(s))$. The minimum exists by the degree bound
proved in Section~\ref{sec:bounds}.

\subsection{A construction with coefficients of absolute value at most one}
\label{sec:sparse}

The choice of $b$ in Proposition~\ref{prop:square} can require large
integers. The next example gives doubly exponential growth of both
degree and reciprocal density using only binomials of degree at most two.
It encodes the order tests related to the finite-field construction
in~\cite{LiLocal} with two alternatives per binary digit.

\begin{proposition}\label{prop:sparse}
For $r\ge1$ put $R=\prod_{3\le l\le 2^r,\ l\ {\rm prime}}l$.
There is a finite geometric object set described by $2r$ quadratic
or linear tests with coefficients in $\{-1,0,1\}$ for which
$\LC=\Q(\zeta_R)$ and $\rho(c)=1/\varphi(R)$.
\end{proposition}
\begin{proof}
Use $t_1,\ldots,t_{r-1},x$, setting $t_0=1$ and $t_r=x$.
For $1\le i\le r$ put
\[
 A_i=[t_{i-1}^2=t_i],\qquad B_i=[t_{i-1}^2=x t_i].
\]
Require $A_i\lor B_i$ for every $i$ and use the tests as predicates.
Successive equations force all $t_i$, including $x$, to be nonzero.
If $x=1$, there is a unique point with every predicate true.
Otherwise exactly one alternative holds at each position. Encode $A_i$
by $b_i=0$ and $B_i$ by $b_i=1$. Then
\[
 \beta_0=0,\qquad \beta_i=2\beta_{i-1}+b_i,\qquad
 t_i=x^{-\beta_i},\qquad x^{1+\beta_r}=1.
\]
Conversely each nonidentity root of the last equation determines a
point with the prescribed alternatives. Thus the proper patterns
are indexed bijectively over $\QB$ by $d=1+\beta_r$ from $2$ through $2^r$.
Over $\F_q$ the pattern $d$ occurs exactly when $\gcd(q-1,d)>1$.

Each such pattern is incomparable with the other proper patterns.
The closure of its true labels is the pattern itself when present
and the full label set when absent, by the point at $x=1$. For odd
$q$ all patterns occur exactly when $q\equiv1\bmod R$, by considering
the prime values of $d$. For geometric Frobenius the cyclotomic
residue is $q^{-1}\bmod R$, which determines $q\bmod R$. Moreover every occurrence test is determined
by $q\bmod R$ and parity. Away from $2R$, the cyclotomic field controls
the closure at every extension degree, and only the identity gives
full recovery. Apply Lemma~\ref{lem:least}.
\end{proof}

For example $r=3$ gives $R=105$ and density $1/48$. The prime number
theorem gives $\log\varphi(R)=\Theta(2^r)$, since
$\log(l-1)$ is comparable to $\log l$ for odd primes. Thus coefficient
height alone cannot remove the double exponential.

\section{One rational slice for all extension degrees}\label{sec:slice}

For systems with infinitely many geometric objects, we first remove
the dependence on the number of variables. Write $t=\sum_i\deg f_i$,
counting constant tests, including zero, with weight zero.
Put $k=\min(n,t)$ and $a=n-k$.

\begin{theorem}[Common slice]\label{thm:slice}
For a general rational affine $k$-plane $W\subseteq\A^n$ and all
sufficiently large primes $p$, uniformly in $q=p^m$, $m\ge1$, and
$I\subseteq[s]$,
\begin{equation}\label{eq:slice}
 |(V_I\cap W)(\F_q)|=q^{-a}|V_I(\F_q)|\big(1+O(q^{-1/2})\big).
\end{equation}
The implied constant and prime threshold may depend on the polynomials
and $W$. In particular, the slice preserves all realized patterns at
these fields and over $\QB$.
\end{theorem}

Here a general plane means any plane in a suitable nonempty Zariski
open subset of the parameter space. When $k=n$ the result is immediate,
and for $k=0$ it follows from constancy. We treat the other cases
using a parallel-plane congruence. Heath-Brown~\cite[Theorem~1]{HB}
proves the stronger modulus $q$ for common zeros, which extends to
cells by inclusion--exclusion.

\begin{lemma}\label{lem:parallel}
Over $\F_q$ of characteristic $p$, the counts of any given cell on
parallel affine planes of dimension $k\ge t$ are congruent modulo $p$.
\end{lemma}
\begin{proof}
Write a plane as $b+Uy$ with $U$ injective and $y\in\F_q^k$.
Sum over $y$ the indicator polynomial
\[
 \prod_{i\in I}(1-f_i(b+Uy)^{q-1})
 \prod_{j\notin I}f_j(b+Uy)^{q-1}.
\]
The sum in $\F_q$ represents the count modulo $p$. Only exponents that
are positive multiples of $q-1$ in every variable can contribute,
since the sum of $1$ over the field vanishes as well. The degree bound
$t(q-1)\le k(q-1)$ leaves only $\prod_j y_j^{q-1}$. Its coefficient
depends only on $U$, since translation cannot change the top homogeneous
part. If the degree is smaller the sum vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:slice}]
Suppose $0<k=t<n$. Partition the cells as in Lemma~\ref{lem:spread}.
We impose two conditions on $W$.

\emph{Pieces of dimension $d>a$.}
For each such piece $Y$, a general $W$ cuts $Y$ in a nonempty
geometrically irreducible variety of dimension $d-a$. Apply Bertini
irreducibility successively to projective closures~\cite[Tag 0G4F]{Stacks}.
At each step the dimension is at least two and the hyperplane
system has no base points. Two general hyperplanes meet the current
projective variety in codimension two, and a third can avoid
containing a chosen component of that intersection. These are the
hypotheses needed for the cited lemma. The boundary meets
a general section in smaller dimension, so the required open part
survives. We may also impose smoothness on the open part by Bertini
in characteristic zero.

\emph{Pieces of dimension $d\le a$.}
Choose the direction $U$ of $W$ so that its projectivization at infinity
misses $\overline Y\cap H_\infty$ for each such $Y$, with $\overline Y$
the projective closure. This is an open condition satisfied generically,
since $(k-1)+(a-1)<n-1$. It ensures that \emph{every} parallel translate
meets $Y$ in at most $\deg\overline Y$ points. Any positive-dimensional
projective intersection would meet infinity, and a finite linear
section has the stated degree bound.

There are only finitely many conditions. They hold on a common
nonempty open of the space of affine planes, since this parameter
space is irreducible. The successive cuts may first be taken on the
space of flags, whose map to the space of final planes is dominant.
The image of the good open is dense and constructible, so it
contains a nonempty open in the space of planes. Rational parameters
are Zariski dense by the usual affine charts. Fix one such $W$.
After removing finitely many primes all conclusions persist. For the
second condition this uses the empty intersection at infinity, which
persists by properness and gives a bound $C$ for the sum of the small
piece counts on any translate, independent of the translate and $q$.

Fix a cell and $q$. If the largest dimension $d$ of a Frobenius-fixed
piece exceeds $a$, let $b$ be the number of fixed pieces of dimension
$d$. Apply Lang--Weil to the large fixed pieces and their
geometrically integral sections as in Lemma~\ref{lem:spread}. Small
pieces contribute $O(q^a)$ before cutting and $O(1)$ after cutting.
The two cell counts are
\[
 b q^d+O(q^{d-1/2})\qquad\text{and}\qquad
 b q^{d-a}+O(q^{d-a-1/2}),
\]
respectively. The leading multiplicity agrees because the large pieces
are cut irreducibly and disjointness is preserved. Nonfixed pieces
cannot supply rational points, even after cutting. This proves
\eqref{eq:slice} in this case.

If there is no fixed piece of dimension greater than $a$, every parallel
translate has count between $0$ and $C$. By Lemma~\ref{lem:parallel}
these integers coincide once $p>C$. The $q^a$ translates partition
$\F_q^n$, so \eqref{eq:slice} holds with zero error, including when
the cell is empty. In fact, if $b_a$ denotes the number of fixed pieces
of dimension $a$, the common integer count is
$q^{-a}|V_I(\F_q)|=b_a+O(q^{-1/2})$ by Lemma~\ref{lem:spread}.
It therefore equals $b_a$ for all sufficiently large $p$. This
argument avoids assuming that zero-dimensional sections are irreducible.

In both cases the constants are uniform because the pieces and their
possible permutations form fixed finite lists. For $p$ large the
relative error is less than one, so the two counts vanish together.
Finally choose sufficiently large primes splitting completely in a
common field of definition for the original and sliced partitions.
Lemma~\ref{lem:spread} identifies the two geometric answers with their
respective prime-field answers, which agree.
\end{proof}

\begin{remark}[Scope of the dimension bound]\label{rem:norm}
Take a cyclic extension of $\Q$ of degree $D$, write its norm in an
integral basis, and use $s$ copies on disjoint blocks, with one extra
free variable. At unramified primes with Frobenius of order $D$ each
block norm vanishes only at the zero vector. The all-zero cell has
relative frequency $p^{-Ds}$, as in the finite-field norm examples
of~\cite{HB}. On a plane of dimension $j<Ds$, a relative approximation
as in~\eqref{eq:slice} would require a positive integer asymptotic to
$p^{j-Ds}$. Moreover a general such plane misses the common zero-block
subspace at almost all these primes. This gives sharpness for relative
counts and for general planes. A specially chosen plane preserving only
existence is a different question.
\end{remark}

\section{From point counts to divisibility of the field degree}\label{sec:component}

A point count is an integer, whereas a pattern asks only whether the
integer vanishes. Reduction of a positive count modulo a prime can
erase it. We first recover the Boolean answer on the connected
components of a characteristic-zero algebraic group. Reduction of
the representation will then suffice.

The component criterion is closely related to algebraic Chebotarev
\cite[Theorem~3]{Rajan} and \cite[Proposition~5.12 and Theorem~6.11]{Serre}.
There a closed conjugacy condition contributes through the components
it contains, up to a set of primes of density zero. Here the Boolean
function is already known to factor through a finite quotient. Two
such functions agreeing at primes of density one agree on a common
finite quotient by \cite[Proposition~3.8]{Serre}. We give the short
direct argument for this special case.

\begin{lemma}[Existence on components]\label{lem:comp}
Let $\Gamma=\Gal(\QB/\Q)$, let $\ell$ be an odd prime, and let
$\sigma:\Gamma\to\GL_b(\Q_\ell)$ be continuous and unramified outside
finitely many primes. Let $H$ be the Zariski closure of the image over
$\overline{\Q}_\ell$. Suppose that $\epsilon:\Gamma\to\{0,1\}$ is a
class function factoring through a finite continuous quotient, and
$T$ is a regular conjugacy-invariant function on $H$ such that for all
but finitely many $p$, with any Frobenius lift at primes unramified
for both $\sigma$ and the finite quotient,
\[
 \epsilon(\frob_p)=1\quad\Longleftrightarrow\quad
 T(\sigma(\frob_p))\ne0.
\]
Then $\epsilon(g)=1$ exactly when $T$ is not identically zero on
$\sigma(g)H^\circ$. In particular $\epsilon$ factors through the
image of $\sigma$ modulo $\ell$ on any stable $\Z_\ell$-lattice.
\end{lemma}
\begin{proof}
Choose an open normal subgroup $N$ through whose quotient $\epsilon$
factors. On the open set $\epsilon=0$ the continuous function
$T\circ\sigma$ vanishes. Otherwise there would be a nonempty
conjugacy-stable open set where the required Frobenius equivalence
fails, contrary to Chebotarev applied to a finite quotient.
The Zariski closure of $\sigma(N)$ contains $H^\circ$, since finitely
many translates of that closed subgroup cover $H$. Thus $\sigma(g)H^\circ$
is contained in the Zariski closure of $\sigma(gN)$. It follows that
$\epsilon(g)=0$ implies that $T$ vanishes identically on
$\sigma(g)H^\circ$.

Conversely the map $\Gamma\to H/H^\circ$ is continuous. Indeed
components are closed for the $\ell$-adic topology, and there are
only finitely many. If $\epsilon(g)=1$, apply Chebotarev in the
joint finite quotient given by $\Gamma/N$ and the component map,
using the conjugacy class of the image of $g$. A good Frobenius
gives a nonzero value on a conjugate component. Conjugacy invariance
therefore gives a nonzero value on the component of $\sigma(g)$.

For the last assertion use a stable lattice, which exists by compactness.
We recall the congruence argument for connectedness
(cf.~\cite[Proposition~2.6]{SZ}). If $u$ in the image is congruent to
$1$ modulo $\ell$, let $e>0$ satisfy $u^e\in H^\circ$.
Since $\ell$ is odd, $\exp(z\log u)$ is given by convergent power series
on $\Z_\ell$. Every defining equation for $H^\circ$, after clearing
determinant denominators, vanishes along this series at $z=e\ell^j$
for $j\ge0$. These values tend to zero. A nonzero convergent power
series cannot have such zeros, so the equations vanish also at $z=1$.
Thus $u\in H^\circ$ and the component map factors through reduction.
\end{proof}

Apply Theorem~\ref{thm:slice} and identify $W$ with $\A^k$ over
$\Q$. For $J\subseteq[s]$ let $Z_J\subseteq W$ be the closed intersection
of the tests in $J$, with $Z_\varnothing=W$. For each odd $\ell$ set
\[
 E_{J,i,\ell}=H_c^i(Z_{J,\QB},\Q_\ell),\qquad
 b_{J,i}=\dim E_{J,i,\ell},\qquad B=\sum_{J,i}b_{J,i}.
\]
Comparison with compactly supported singular cohomology
\cite[Theorem~4.1]{Serre} makes $b_{J,i}$ independent of $\ell$. We use the direct sum representation
on these spaces. Constructibility and base change for compact supports
give, after removing finitely many primes (including $\ell$),
unramified representations and the trace formula
\[
 |Z_J(\F_{p^m})|=\sum_i(-1)^i\Tr(\frob_p^m\mid E_{J,i,\ell})
\]
for all $m$ (see~\cite[Theorems~4.13 and 6.1]{Serre}). Indeed one may spread the
finite list over an open of $\operatorname{Spec}\Z[1/\ell]$ and shrink
until all the higher direct images with compact supports are lisse.

For the sliced cell of $I$, inclusion--exclusion gives the regular
function on the Zariski closure of the direct sum
\begin{equation}\label{eq:trace}
 T_I(u)=\sum_{J\supseteq I}\sum_i(-1)^{|J|-|I|+i}\Tr(u_{J,i}),
\end{equation}
where $u_{J,i}$ is its indicated diagonal block. Its value at a good
Frobenius power is the cell count. The finite-quotient hypothesis of
Lemma~\ref{lem:comp} for membership of $I$ follows independently from
Lemma~\ref{lem:spread}. Applying Lemma~\ref{lem:comp} to all cells,
using a direct sum of stable lattices, shows that the joint residual
image controls the entire pattern function. The field cut out by the
kernel of the residual representation thus contains $\LP$. This proves
\begin{equation}\label{eq:divgl}
 [\LC:\Q]\ \mid\ [\LP:\Q]\ \mid\
 \prod_{J,i}|\GL_{b_{J,i}}(\F_\ell)|\qquad(\ell\text{ odd prime}).
\end{equation}
We take $|\GL_0(\F_\ell)|=1$. Changing the slice does not change the pattern field by
Theorem~\ref{thm:slice} and Lemma~\ref{lem:least}. The trace argument
uses only degree-one primes to identify functions on $\Gamma$. Equality
on $\Gamma$ determines all powers, even if the finite exceptional sets
used to prove \eqref{eq:divgl} vary with $\ell$. If the joint Zariski
closure is connected for one $\ell$, the pattern field is trivial.

\Needspace{9\baselineskip}
\section{Bounds independent of the number of variables}\label{sec:bounds}

Serre~\cite[Theorem~6.18 and the remark following its proof]{Serre}
bounds the denominator of a density and gives the refinement by
individual cohomology groups. Equation~\eqref{eq:divgl} allows the same
arithmetic calculation for the degree of the least joint pattern field.
This can be a larger integer, as the example of degree $13\,824$ and
density $125/512$ illustrates.
For $b\ge0$ use Serre's integer $M'(b)$ from~\cite[\S6.3.4]{Serre},
given at each prime $r$ by
\[
 v_r(M'(b))=\sum_{j\ge0}\left\lfloor\frac{b}{(r-1)r^j}\right\rfloor
 +\begin{cases}\lfloor b/2\rfloor&r=2,\\0&r>2.\end{cases}
\]
In particular $M'(0)=1$. This includes the extra factor
$2^{\lfloor b/2\rfloor}$ relative to the classical Minkowski number.

\begin{theorem}\label{thm:arith}
With the notation of Section~\ref{sec:component},
\begin{equation}\label{eq:div}
 [\LP:\Q]\ \mid\ \prod_{J,i} M'(b_{J,i})\ \mid\ M'(B),
 \qquad B\le 7^s(4D+2)^k,\qquad k\le Ds.
\end{equation}
For $D\ge2$ one also has
\begin{equation}\label{eq:hypbound}
 B\le\frac{D}{D-1}D^k(D+1)^s.
\end{equation}
Moreover $\log M'(B)=B\log B+O(B)$ with an absolute implied constant.
\end{theorem}
\begin{proof}
Use the prime-by-prime calculation of~\cite[Lemma~6.19]{Serre} in
\eqref{eq:divgl}. For a fixed odd $r$, take an odd prime $\ell\ne r$
generating $(\Z/r^2\Z)^\times$. For $r=2$ take
$\ell\equiv3\bmod 8$. Dirichlet's theorem supplies these choices.
The same $\ell$ works for all blocks. For a block of size $b$,
\[
 v_r(|\GL_b(\F_\ell)|)=\sum_{j=1}^b v_r(\ell^j-1).
\]
For odd $r$ the summand is zero unless $r-1$ divides $j$, when it is
$1+v_r(j)$ by lifting the exponent. For $r=2$ it is $1$ at odd $j$
and $2+v_2(j)$ at even $j$. This gives $v_r(M'(b))$ in each case.
Summing proves the first divisibility, and superadditivity of each
floor term proves the second.

For $u=|J|>0$ and $k>0$, Wan and Zhang~\cite[Theorem~1.1.2]{WZ}
give
\[
 \sum_i b_{J,i}\le 3^u\binom{k+u-1}{u-1}(2D+1)^k
 \le 6^u(4D+2)^k.
\]
If $u>k+1$ one may first use the reduction to $k+1$ equations
in that estimate, since the bound increases with $u$. For $u=0$
or $k=0$ the sum is at most one. Summing over $J$ proves the
bound for $B$.

We prove~\eqref{eq:hypbound} by replacing the complement of each
intersection by a smooth hypersurface with the same total compactly
supported Betti number. Work over $\mathbb C$ by comparison, and
denote this total by $b_c$. For $u=|J|>0$ suppose $k>0$ and $Z_J$ is
properly contained in $\A^k$. Put $U=\A^k\setminus Z_J$. Excision gives
\[
 b_c(U)=1+b_c(Z_J).
\]
Indeed $H_c^i(\A^k)$ vanishes except in degree $2k$, where it has rank
one, and $H_c^i(Z_J)=0$ for $i>2k-2$. In the long exact sequence the
lower groups of $Z_J$ therefore occur shifted by one in $U$.

For the restricted polynomials $g_i$ on the slice, use the explicit
form of Jouanolou's trick in Asok~\cite[Proposition~2.2]{Asok}. Set
\[
 H_J=\left\{(x,y)\in\A^{k+u}:
                 \sum_{i\in J}y_i g_i(x)=1\right\}.
\]
The projection to $U$ is locally an affine $(u-1)$-space bundle,
since some $g_i(x)$ is nonzero. In particular $H_J$ is smooth.
Over $\mathbb C$ the continuous section with coordinates
$\overline{g_i(x)}/\sum_{j\in J}|g_j(x)|^2$ gives a deformation
retraction onto a copy of $U$ by straight lines in the fibres.
Thus the ordinary Betti totals agree. Both varieties are smooth, so
Poincar\'e duality gives $b_c(H_J)=b_c(U)$ as well.

The degree of $H_J$ is at most $D+1$. Applying the hypersurface
estimate of Wan and Zhang~\cite[Example~4.2.3]{WZ} in dimension
$k+u$ of the ambient space gives
\[
 b_c(Z_J)=b_c(H_J)-1
       \le\sum_{j=1}^{k+u} D^j
       \le\frac{D}{D-1}D^{k+u}.
\]
The last bound also covers $J=\varnothing$, $k=0$ and $Z_J=\A^k$,
since then $b_c(Z_J)\le1$. Sum over $J$ and use
$\sum_J D^{|J|}=(D+1)^s$.

Finally $B!\mid M'(B)$ by Legendre's formula. On the other side,
dropping floors gives
\[
 \log M'(B)\le B\sum_{r\le B+1,\ r\ {\rm prime}}
             \frac{r\log r}{(r-1)^2}+\frac B2\log 2
             = B\log B+O(B).
\]
The last equality follows from Mertens' estimate for
$\sum_{r\le x}(\log r)/r$ over primes, since the difference of the
summands is $O((\log r)/r^2)$. Stirling's formula gives the lower bound.
\end{proof}

For quadratic tests $k\le2s$. At this dimension bound,
\eqref{eq:div} gives $B\le700^s$, while~\eqref{eq:hypbound} gives
$B\le 2\cdot12^s$. These estimates bound the cohomological input to $M'$.
When $D$ grows with $k,s$ fixed, the first bound in~\eqref{eq:div}
has better dependence on $D$.

The leading term in the estimate by total $B$ is attained asymptotically.
Take $n=s=1$ and a polynomial of degree $D$ with $D$ distinct roots
and group $\Sym_D$ as in Lemma~\ref{lem:prod}. The two closed
intersections are the line and the root set, so $B=D+1$. The
fixed-point test has least degree $D!$ by the proof of
Theorem~\ref{thm:mixed}. This comparison allows $D$ to grow.

\begin{proof}[Completion of Theorems~\ref{thm:main} and~\ref{thm:dens}]
At fixed $D$ the bound for $B$ is exponential in $s$, so
\eqref{eq:div} gives $M_D(s)\le 2^{2^{O_D(s)}}$ independently of $n$.
For $D\ge2$ the finite case gives the opposite scale. The bounded
positive integer degrees have a maximum. By Lemma~\ref{lem:least}
the available densities are positive rationals with bounded denominators,
so their minimum is also attained. Section~\ref{sec:density} proves the
claimed estimates for these densities.

For linear tests, outside finitely many primes all ranks and consistency
conditions of the systems of equalities are unchanged. Any nonempty
geometric cell is an affine space with finitely many proper hyperplanes
removed, allowing also constant nonzero restrictions. Each proper
hyperplane excludes a fraction $1/q$ of that space over $\F_q$.
Thus $q>s$ suffices to realize the cell, and a zero-dimensional affine
space already gives a point. All patterns agree with the geometric
ones for every extension at good primes $p>s$. This proves
$M_1(s)=\Delta_1(s)=1$.
\end{proof}

\begin{remark}
The exact formula~\eqref{eq:exact} is restricted to finite geometric
object sets. The bounds above do not identify the optimal exponential
base for $\log M_D(s)$ in unrestricted dimension. They also leave
the discriminant and the exceptional characteristics uncontrolled.
For example $x^2-r$ with $r$ a varying odd prime has control degree
two for its root test and unbounded field discriminant. Even a constant
test $r=0$ can require excluding an arbitrarily large characteristic.
\end{remark}

\Needspace{14\baselineskip}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}